\documentclass[10pt,a4paper,leqno]{amsart}
\usepackage{amsmath,amssymb}
\usepackage[textwidth=160mm,textheight=249mm,centering]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue]{hyperref}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newcommand{\R}{\mathbb R}

\allowdisplaybreaks
\author{Eren Ercan}
\thanks{\href{mailto:eren321@gmail.com}{\texttt{eren321@gmail.com}}}
\date{1 January 2027}
\title[Gaussian Chernoff information at fixed Jeffreys divergence]{Sharp bounds for Gaussian Chernoff information \\ at fixed Jeffreys divergence}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Sharp bounds for Gaussian Chernoff information at fixed Jeffreys divergence},
 pdfkeywords={Chernoff information, Gaussian hypothesis testing, Jeffreys divergence, skew Bhattacharyya distance, log determinant inequality, low-rank covariance perturbation},urlcolor=blue}
\theoremstyle{definition}
\newtheorem*{slateconjecture}{Conjecture}
\newtheorem{slatequestion}{Question}
\begin{document}
\begin{abstract}
For two Gaussian laws with arbitrary means and positive definite covariances we determine the full range of Chernoff information at fixed sum $J$ of their directed relative entropies. The largest value is $J/8$, attained by a pure mean shift. The smallest is attained by changing a single variance at equal means. Every intermediate value occurs in one dimension. We also determine both extrema at every fixed skew parameter and the optimal covariance rank when the means agree. The resulting weighted log determinant inequalities control the modulus of a completed automorphic $L$-function between consecutive simple zeros.
\end{abstract}
\maketitle

\section{Chernoff information at given Jeffreys divergence}
For two nondegenerate Gaussian densities $p,q$ on $\R^n$ let
\[
 J=D_{\rm KL}(p\Vert q)+D_{\rm KL}(q\Vert p),\qquad
 C=\max_{0\le t\le1}\left(-\log\int p^tq^{1-t}\right).
\]
All logarithms are natural. The first quantity adds the two directed relative entropies. The second determines the optimal Bayesian error exponent for independent repetitions with fixed positive priors. The following bounds require only $J$.

\begin{thm}\label{arbitrary}
Put $D=2J$ and, for $v>0$, write
\[
 r(v)=1+\tfrac12(v+\sqrt{v^2+4v}),\qquad
 m(v)=\frac{r(v)-1}{\log r(v)},\qquad
 c(v)=\log m(v)-1+1/m(v),
\]
with $c(0)=0$. For arbitrary means and positive definite covariances,
\[
 \boxed{\qquad \tfrac12 c(2J)\le C\le J/8.\qquad}
\]
Both bounds are attained in every dimension at every $J$. Equal means and one variance ratio $r(2J)$ attain the lower bound. Equal covariances and a mean shift attain the upper bound. Every intermediate value occurs already in dimension one.

For equal means and covariance difference of rank at most $k$, $1\le k\le n$, the largest possible $C$ is $k c(2J/k)/2$. The lower endpoint is unchanged.
\end{thm}

Nielsen \cite[Propositions~10 and~11]{Nielsen} treats the Chernoff information of given univariate Gaussian pairs and of centered Gaussians with proportional covariances. Here we optimize over both laws, including the allocation of relative entropy between a change of mean and a change of covariance. The minimizing pair is especially sensitive to the order of optimization. Minimizing separately for each skew parameter would allow the two laws to exchange roles as the parameter varies.

\subsection{A tangent formula for changes of mean}
Whiten the first law, subtract its mean and diagonalize the second covariance by an orthogonal transformation. In these coordinates the two laws have parameters $(0,I)$ and $(b,\operatorname{diag}(q_i))$. Let
\[
 v_i=q_i+q_i^{-1}-2,\qquad w_i=v_i+(1+q_i^{-1})b_i^2.
\]
Thus $D=\sum_i w_i$. Write $f_t(q)=\log(1-t+tq)-t\log q$,
$F(v)=f_t(r(v))$ and $G(v)=f_t(1/r(v))$. Let $H_i=F$ if $q_i\ge1$ and $H_i=G$ otherwise. A coordinate with $q_i=1$ may use either convention. Then
\begin{equation}\label{tangent}
 -2\log\int p^tq^{1-t}
 =\sum_i\big[H_i(v_i)+(w_i-v_i)H_i'(v_i)\big].
\end{equation}
Indeed completing the square gives the additional term $t(1-t)b_i^2/(1-t+tq_i)$, and direct differentiation gives
\[
 H_i'(v_i)=\frac{t(1-t)}{1+(1-t)/q_i+tq_i}.
\]
Both derivatives at zero equal $t(1-t)/2$.

\begin{prop}\label{skewmeans}
Fix $0<t\le1/2$ and put $a=\frac12\log((1-t)/t)$, $v_0=2\cosh a-2$ and $s=\min(D,v_0)$. Over all pairs with $2J=D$, the range of the left hand side of \eqref{tangent} is
\[
 [G(D),\, F(s)+(D-s)F'(s)] .
\]
In particular a single coordinate can attain the upper endpoint by using the variance ratio $r(s)$ and spending the remaining cost on its mean.
\end{prop}
\begin{proof}
Writing $u=\log r(v)$ gives $v=2\cosh u-2$ and
\[
 F'(v)=\frac{t(1-t)}{1+2\sqrt{t(1-t)}\cosh(u-a)}.
\]
For $G'$ replace $u-a$ by $u+a$. Thus $G$ is concave and $G'\le F'$. Every tangent cost at $v\le w$ is at least $G(w)$. Concavity and $G(0)=0$ give the lower bound. The derivative of $F(v)+(w-v)F'(v)$ with respect to $v$ is $(w-v)F''(v)$. Hence its maximum occurs at $\min(v_0,w)$. This upper envelope as a function of $w$ is convex, being $F$ up to $v_0$ followed by a linear continuation. Its value at zero is zero, so the upper bound follows by combining coordinates. At fixed $D$, varying the single variance continuously from $1/r(D)$ to $r(D)$ and taking $b_1=\sqrt{(D-v_1)/(1+q_1^{-1})}$ fills the interval.
\end{proof}

\subsection{Choosing an orientation for the lower bound}
Fix $D>0$, put $U=\log r(D)$, and now choose
\[
 t=\frac1U-\frac1{e^U-1}.
\]
This lies in $(0,1/2)$ and maximizes $f_t(e^U)$, by differentiating in $t$. In particular $F(D)=c(D)$. The next two estimates prevent the use of several coordinates, possibly with opposing covariance changes, from decreasing the optimized exponent.

\begin{lem}\label{orient}
At this $t$ one has
\[
 \frac{F(s)}s\le F'(0)\quad(D/2\le s\le D),\qquad
 F(D-y)+G(y)\ge F(D)\quad(0\le y\le D/2).
\]
\end{lem}
\begin{proof}
First $a\le U/6$. In fact $\tanh a=1-2t=\coth(U/2)-2/U$. With $z=U/6$ the desired inequality is equivalent to
$\sinh(4z)+\sinh(2z)\ge6z\cosh(2z)$, which holds coefficientwise by $2\cdot4^j+1\ge3(2j+1)$ for integers $j\ge0$.
Since $\log r(s)=2\operatorname{arsinh}(\sqrt{s}/2)$, concavity of $\operatorname{arsinh}$ gives $\log r(s)\ge U/\sqrt2>4a$ for $s\ge D/2$.

Write $L(u)=F'(2\cosh u-2)$. The quantity $L(u)-L(0)$ is positive on $(0,2a)$ and negative beyond $2a$. For $0<z<2a$ one has
\[
 \frac{L(2a-z)-L(0)}{L(0)-L(2a+z)}
   =\frac{\tanh(a-z/2)}{\tanh(a+z/2)}<1,
\]
using $2\sqrt{t(1-t)}=1/\cosh a$. The weight $2\sinh u$ in $dv$ is increasing. Pairing these terms in the integral from zero to $\log r(s)$ proves the first estimate, strictly.

For the second estimate the derivative in $y$ has the sign of
$\log r(D-y)-\log r(y)-2a$ by the derivative formulas. Hence the minimum occurs at an endpoint. At $D/2$ the sum is $\log(1+t(1-t)D/2)$. To compare it with $c(D)$, put
\[
 x=1-\frac{U}{e^U-1},\qquad z=1-\frac{1-e^{-U}}{U},\qquad B=1-x+xz/2 .
\]
Then $B=(1+t(1-t)D/2)/m(D)$ and the required inequality is $\log B+x\ge0$. Differentiation in $U$ gives
\[
 2B(\log B+x)'=
 \frac{\big(U^2e^U-(e^U-1)^2\big)^2}{e^U U^2(e^U-1)^3}.
\]
The assertion follows from the limit at zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{arbitrary}]
Only $D>0$ needs consideration. Exchange the laws if necessary so that the coordinates with $q_i\ge1$ carry total cost $s\ge D/2$. Indeed under reversal the ratios invert and the individual $w_i$ are unchanged. Use the preceding choice of $t$. On the first group each tangent cost is at least $\min(w_i F'(0),F(w_i))$ by the sign change of $F''$. The minimum of $F(v)/v$ for $0<v\le s$ is bounded below by $\min(F'(0),F(s)/s)$ since $vF'(v)-F(v)$ first increases and then decreases. Thus Lemma~\ref{orient} gives a total of at least $F(s)$ in this group. The other group costs at least $G(D-s)$ by concavity. The second inequality of the lemma proves $2C\ge c(D)$. A single centered coordinate realizes equality.

For each $t$, both derivatives are at most $t(1-t)/(1+2\sqrt{t(1-t)})\le1/8$. This bounds \eqref{tangent} by $D/8$, attained with equal covariances at $t=1/2$. The one-dimensional continuous path in Proposition~\ref{skewmeans} connects the extremizers, and the maximum over the compact weight interval is continuous along it.

Finally $c(v)/v$ decreases strictly. At any $v>0$, choose the above optimizing weight with $D=v$. Differentiation of the optimized value gives $c'(v)=F'(v)$. The strict first inequality of Lemma~\ref{orient} gives $F(v)/v<F'(0)$. Since $F'$ increases then decreases, this implies $F'(v)<F(v)/v$. For centered pairs we may therefore bound $2C\le\sum_i c(v_i)$, but to attain the asserted rank bound we use the common weight. The fixed-weight extremal law of Theorem~\ref{rank} below gives $2C\le\max_{1\le j\le k} j c(D/j)=k c(D/k)$. Scaling $k$ coordinates by $r(D/k)$ attains the bound.
\end{proof}

\section{An extremum with a variable rank}
Suppose two centered Gaussian laws have known symmetrized relative entropy. How large can the error exponent in testing one against the other be? Nielsen \cite[Proposition~11]{Nielsen} evaluates the Chernoff information when one covariance is a scalar multiple of the other. Here the covariances are free to vary at fixed Jeffreys divergence. Theorem~\ref{rank} shows that a common scaling on an optimally chosen subspace suffices at every fixed weight. It also determines the opposite extremum. The centered calculation below also gives a finite formula before the rank optimization.

For positive definite $n\times n$ matrices $A,B$ and $0<t<1$ define
\begin{align*}
 J_t(A,B)&=\log\det((1-t)A+tB)-(1-t)\log\det A-t\log\det B,\\
 D(A,B)&=\operatorname{tr}(A^{-1}B+B^{-1}A-2I).
\end{align*}
For real covariance matrices, $D/2$ is the sum of the two directed relative entropies of the centered Gaussian laws. The midpoint case of $J_t$ is the S-divergence \cite{S}. Weighted divergences of this kind occur in covariance geometry and Gaussian testing \cite{C}. We ask how far the gap can vary when only $D$ and an upper bound on the rank of the change are known.

Let
\[
 f_t(q)=\log(1-t+tq)-t\log q,\qquad
 r(v)=1+\tfrac12(v+\sqrt{v^2+4v}).
\]
Thus $r(v)+r(v)^{-1}-2=v$ and $r(v)\ge1$. Swap the matrices and replace $t$ by $1-t$ if necessary so $0<t\le1/2$.

\begin{thm}\label{rank}
If $\operatorname{rank}(B-A)\le m\le n$, $m\ge1$ and $D(A,B)=D$, then
\[
 \boxed{\quad f_t(1/r(D))\le J_t(A,B)
 \le\max_{1\le k\le m} k f_t(r(D/k)).\quad}
\]
Both bounds are attained for every $D\ge0$. For $D>0$ and $t<1/2$, the minimizing generalized eigenvalues consist of $1/r(D)$ and ones. Every maximizer has $k$ copies of $r(D/k)$ and otherwise ones, for some maximizing $k$.
\end{thm}

At $t=1/2$ the answer simplifies to
\begin{equation}\label{mid}
 \tfrac12\log(1+D/4)\le J_{1/2}\le\tfrac m2\log(1+D/(4m)).
\end{equation}
Here each nonunit eigenvalue can be independently inverted. The issue away from the midpoint is that the upper branch changes convexity. For every $0<t<1/2$ and every desired rank $k$ there is a positive $D$ at which this rank uniquely maximizes the gap among all dimensions.

The same optimization occurs in the study of real zeros. Each zero exterior to a gap contributes a positive ratio $q$ of endpoint distances, and the logarithm of the modulus above its interpolated chord adds $f_t(q)$. The trace cost $D$ then becomes a difference of endpoint derivatives.

\section{Proof of the extremal law}
Write $q_i$ for the eigenvalues of $A^{-1/2}BA^{-1/2}$. Then $J_t=\sum_i f_t(q_i)$ and $D=\sum_i v_i$ with $v_i=q_i+q_i^{-1}-2$. Every list of positive $q_i$ is realizable by a diagonal matrix relative to $I$. For $v>0$ on either branch $q=r(v)^{\pm1}$,
\begin{equation}\label{slopes}
 \frac{d f_t(q)}{dv}=\frac{t(1-t)}{1+(1-t)/q+tq}.
\end{equation}
The two derivatives agree at zero by continuity. The upper branch $q=r(v)$ gives the larger derivative for $t<1/2$, and strictly larger value for $v>0$. The lower branch is strictly concave, so combining all the mass in one coordinate minimizes its sum. Indeed for a concave function vanishing at zero the values at $x,y$ add to at least the value at $x+y$. The midpoint formula follows by concavity of $f_{1/2}(q)=\frac12\log(1+v/4)$ in $v$.

\begin{lem}\label{allocation}
Let $t<1/2$ and $F(v)=f_t(r(v))$. At every local maximum of $\sum_i F(v_i)$ in the relative interior of a face of the simplex $\sum v_i=D$, the positive coordinates are equal.
\end{lem}
\begin{proof}
Put $u=\log r(v)$ so $v=2\cosh u-2$ and let $u_0=\frac12\log((1-t)/t)$. Equation \eqref{slopes} becomes
\[
 F'(v)=\frac{t(1-t)}{1+2\sqrt{t(1-t)}\cosh(u-u_0)} .
\]
If two positive unequal coordinates $v<w$ occur, stationarity equates their derivatives. Their parameters are $u_0-z$ and $u_0+z$, $0<z<u_0$. The derivatives of the last display with respect to $u$ are opposite, the first positive. Division by $2\sinh u$ gives $F''(v)+F''(w)>0$. Transferring mass between these two increases the objective to second order, a contradiction.
\end{proof}

Compactness and the lemma give Theorem~\ref{rank}, including the equality claims.

\begin{prop}\label{choose}
If $t<1/2$, there is a unique positive solution $v_*$ of
\[
 v F'(v)=F(v).
\]
It suffices to try the floor and ceiling of $D/v_*$ clipped to $[1,m]$. Without a rank bound the same rule applies with only the lower clipping at $1$.
\end{prop}
\begin{proof}
The function $vF'(v)-F(v)$ starts at zero, increases up to $u=u_0$ and decreases thereafter, by \eqref{slopes}. It tends to $-\infty$ since $vF'(v)\to1-t$ and $F(v)\to\infty$. Thus $F(v)/v$ has a unique peak. Now $kF(D/k)=D F(D/k)/(D/k)$ for $D>0$. Taking $D=kv_*$ gives the prescribed unique rank.
\end{proof}
\subsection*{A change of rank eighteen}
For $D=10$ and $t=1/4$ the unconstrained maximizing rank is $18$. In fact, with $v=10/k$, the following enclosures locate the continuous peak between the two rows and then compare them.
\[
 \begin{array}{c|c|c}
 k&10^6(vF'(v)-F(v))& kF(v)\\ \hline
 17&(-101,-100)&(0.997242,0.997244)\\
 18&(0.98,0.99)&(0.997290,0.997291)
 \end{array}
\]
For direct verification take $r(10/17)$ and $r(10/18)$ between $2.11554353198$, $2.07321228129$ respectively and these numbers plus $10^{-11}$, by squaring. For each logarithm of $x$ sum $2\sum_{j=0}^{14}z^{2j+1}/(2j+1)$ at $z=(x-1)/(x+1)$ with remainder at most $2|z|^{31}/(31(1-z^2))$. The accompanying implementation uses the sign of $vF'(v)-F(v)$ to bisect the integer ranks.

\section{Statistical consequences}
Let $p_A,p_B$ be the densities of the centered real Gaussian laws. Completing the Gaussian integral and taking determinants gives
\[
 -\log\int_{\R^n}p_A^t p_B^{1-t}=\tfrac12 J_t(A,B).
\]
Indeed $\det(tA^{-1}+(1-t)B^{-1})=\det(tB+(1-t)A)/(\det A\det B)$. Thus Theorem~\ref{rank} bounds every fixed Chernoff exponent. Optimizing also in $t$ has a finite formula.

\begin{cor}
The largest Chernoff information among the pairs in Theorem~\ref{rank} at $D>0$ is
\[
 \tfrac12\max_{1\le k\le m} k\left(
 \log\frac{q_k-1}{\log q_k}-1+\frac{\log q_k}{q_k-1}\right),\qquad q_k=r(D/k).
\]
In every dimension the information is at most $D/16$ and this coefficient is sharp.
\end{cor}
\begin{proof}
Interchange the maximum over $t$ with the finite maximum over ranks, using symmetry to take $t\le1/2$. For $q>1$ strict concavity gives optimizer $t=1/\log q-1/(q-1)$, lying in $(0,1/2)$ since $\log q>2(q-1)/(q+1)$ and $\log q<q-1$. Substitution gives the formula. By \eqref{slopes} both branches have derivative at most $t(1-t)/(1+2\sqrt{t(1-t)})\le1/8$. Sharpness follows as $D\downarrow0$ from \eqref{mid}.
\end{proof}

The upper bound in Theorem~\ref{rank} also gives a lower confidence bound on the rank of a covariance change. Given $D\le D_+$ and $J_t\ge L$, exclude every $m$ whose displayed maximum at $D_+$ is less than $L$. Monotonicity follows from \eqref{slopes}. This inference is exact given the two inequalities alone, since a maximizing diagonal pair realizes every nonexcluded rank cap.

\section{The shape between two zeros}
Let $P$ be real entire of order less than two with only real zeros. Let $a<b$ be consecutive simple zeros, $\Delta=b-a$. Set
\[
 D=\Delta\left(\frac{P''(a)}{2P'(a)}-\frac{P''(b)}{2P'(b)}\right)+2,\qquad
 R(t)=\frac{|P(a+t\Delta)|}{\Delta t(1-t)|P'(a)|^{1-t}|P'(b)|^t}.
\]
\begin{thm}\label{shape}
For $0<t<1$ let $\tau=\min(t,1-t)$. Then
\[
 f_\tau(1/r(D))\le\log R(t)\le
 \sup_{k\ge1}k f_\tau(r(D/k))\le D/8.
\]
For $t\ne1/2$ the supremum uses at most two trials by Proposition~\ref{choose}. In particular,
\[
 \sqrt{1+D/4}\le R(1/2)\le e^{D/8}.
\]
The first and second inequalities of the general formula are sharp for every $D,t$ over real-rooted polynomials of unrestricted degree.
\end{thm}
\begin{proof}
Divide $P$ by $(z-a)(z-b)$, obtaining $G$. The difference $\Delta((G'/G)(a)-(G'/G)(b))$ equals the displayed $D$. For an exterior zero $\gamma$ put $q_\gamma=(b-\gamma)/(a-\gamma)$. Hadamard factorization gives
\[
 D=\sum_\gamma(q_\gamma+q_\gamma^{-1}-2),\qquad
 \log R(t)=\sum_\gamma f_t(q_\gamma).
\]
The affine logarithms of exponential factors cancel in both identities. The first series converges by the order bound, the second by \eqref{slopes}. Apply Theorem~\ref{rank} to finite lists and use monotonicity in the budget $D$. Every $q>0$ other than one occurs at $\gamma=(qa-b)/(q-1)$, so finite extremizers yield polynomials, or an extremizing sequence in the midpoint case.
\end{proof}

For example, with $W(t)=\Delta t(1-t)|P'(a)|^{1-t}|P'(b)|^t$, for every $p>0$
\[
 \Delta\int_0^1 W(t)^p e^{p f_\tau(1/r(D))}\,dt
 \le \int_a^b |P(x)|^p dx
 \le \Delta e^{pD/8}\int_0^1 W(t)^p\,dt .
\]
For any unitary cuspidal representation over a number field use $P(z)=c\Lambda_\pi(1/2+iz)$ with a phase making it real on the real axis. Multiply by $(z+\beta)^2+1/4$ for the norm twist $|\cdot|^{i\beta}$. OpenAI \cite[Theorem 1.1 and \S4]{O} gives the required zero location and order. Thus two derivatives at each endpoint bound the whole intervening critical-line profile, without sampling inside the gap.

\section*{Single observations and simultaneous testing}

Theorem~\ref{arbitrary} singles out a mean shift for the largest
error exponent.  For a single observation the relevant quantity
is $T(p,q)=\frac12\int|p-q|$.  The likelihood ratio now enters
through a threshold at one, whereas \eqref{tangent} controls
its fractional moments.  Write $\Phi$ for the standard normal
distribution function.

\begin{slateconjecture}
For any two nonsingular Gaussian laws with Jeffreys divergence $J$,
\[
 T(p,q)\le 2\Phi(\sqrt{J}/2)-1,
\]
with equality for $J>0$ precisely when the covariances agree.
Thus a pure mean shift would minimize the error for equal priors
at every sample size, including one.
\end{slateconjecture}

\begin{slatequestion}
At each $J>0$, what is the smallest possible $T(p,q)$ over all
dimensions?  Does dimension two suffice, and where does the optimum
change between a single variance ratio $r(2J)$, two reciprocal ratios
$r(J),1/r(J)$, and other configurations?  The reciprocal pair puts a
saddle of the log likelihood at the decision threshold.
\end{slatequestion}

\begin{slatequestion}
For $m\ge3$ Gaussian laws $p_1,\ldots,p_m$ with all pairwise
Jeffreys divergences equal to $J>0$, what is the infimum over
dimensions and laws of
$\max_{i<j} C(p_i,p_j)$?  In particular, is there a strictly
positive gap above $c(2J)/2$ independent of dimension?  Here
even the most distinguishable pair must be kept close, and
the orientations used in Lemma~\ref{orient} must arise from a
single family of covariances.
\end{slatequestion}


\begin{thebibliography}{9}
\bibitem{C} A. Cichocki, S. Cruces and S. Amari, \emph{Log-determinant divergences revisited: alpha-beta and gamma log-det divergences}, Entropy \textbf{17} (2015), 2988--3034.
\bibitem{S} S. Sra, \emph{Positive definite matrices and the S-divergence}, arXiv:1110.1773.
\bibitem{Nielsen} F. Nielsen, \emph{Revisiting Chernoff information with likelihood ratio exponential families}, \href{https://arxiv.org/abs/2207.03745}{arXiv:2207.03745}.
\bibitem{O} OpenAI, \emph{The grand Riemann hypothesis and the generalized Ramanujan conjecture}, The arithmetic tensor curve, VII, Family 389, 30 December 2026, \href{https://github.com/openai/math/blob/main/preprints/The-arithmetic-tensor-curve-December-30-2026/VII/paper.pdf}{openai/math}.
\end{thebibliography}
\end{document}